\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.02in,top=.86in,bottom=.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Dense orthogonal colourings of the sphere},
  pdfsubject={Dense colour classes in the orthogonality graph of the two-sphere}]{hyperref}
\definecolor{inkblue}{HTML}{204F70}
\definecolor{sea}{HTML}{197066}
\definecolor{ochre}{HTML}{A35119}
\definecolor{plum}{HTML}{814C7F}
\definecolor{linegray}{HTML}{73818A}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\RP}{\mathbb {RP}}
\newcommand{\Sph}{S^2}
\newcommand{\dc}{\chi_{\mathrm d}}

\newcommand{\eps}{\varepsilon}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\id}{\mathrm{id}}
\title{\bfseries Dense orthogonal colourings of the sphere}
\author{}
\date{}
\begin{document}
\begin{center}
{\LARGE\bfseries Dense orthogonal colourings of the sphere\par}
\vspace{.52em}
{\small Research draft for Proofs and People \(\cdot\) 23 November 2026\par}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000036}{\underline{Proofs and People project P000036}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}\noindent
How many colours suffice to colour the unit sphere in \(\R^3\) if perpendicular vectors must have different colours and each colour must occur in every open cap? We construct a six-colouring, improving the nine-colour bound of Jineon Baek recorded by Holmsen and Lee. The unrestricted minimum is therefore one of \(4,5,6\). We prove that every proper four-colouring whose classes are Lebesgue measurable, or whose classes all have the Baire property, is octahedral. We also construct a countable dense independent set whose orthogonal neighbourhood has chromatic number exactly three. This gives a dense seven-colouring whose classes are simultaneously Lebesgue measurable and have the Baire property.
\end{abstract}

\section{The problem}\label{sec:intro}
Let \(G\) be the graph on the unit sphere \(\Sph\subset\R^3\) in which \(x\) and \(y\) are adjacent if \(x\cdot y=0\). Every vertex \(x\) has a great circle of neighbours, its \emph{polar}
\[
 E(x)=\{y\in\Sph:x\cdot y=0\}.
\]
Write \(N(A)=\bigcup_{a\in A}E(a)\) and let \(\dc(G)\) be the least number of colours in a proper colouring of \(G\) in which each colour class is dense in the usual topology. Holmsen and Lee asked for \(\dc(G)\) and recorded Baek's upper bound of nine \cite[§4.2]{HL}. Didin and Voronov also discuss this question in their work on dense colour classes for Euclidean distance graphs \cite{DV}.

The ordinary chromatic number of \(G\) is four \cite{Simmons,GZ,HL}. One can see the upper bound by colouring opposite open octants alike and assigning boundary points appropriately. More explicitly, take the following four regions, together with their antipodes, as in \cite[§1]{HL}.
\[
\begin{array}{ll}
 x>0,\quad y\ge0,\quad z\ge0, & x\le0,\quad y>0,\quad z\ge0,\\
 x\le0,\quad y\le0,\quad z>0, & x>0,\quad y<0,\quad z>0 .
\end{array}
\]
These four antipodally symmetric sets partition \(\Sph\). Within each displayed region all coordinate products of two points are nonnegative, and at least one is positive. Denote this Borel four-colouring by \(b\), numbering the regions in reading order. More generally, a proper four-colouring is \emph{octahedral} if some orthonormal basis pairs its eight closed octants into four opposite pairs, one containing each colour class \cite{HL}. Each open octant is then monochromatic.

The lower bound comes from a finite configuration. We give the argument because the same finite obstruction will be used twice in Section~\ref{sec:rigid}. Work with rays, identifying a vector and all its nonzero scalar multiples. Take the three coordinate axes, the six face diagonals \(e_j\pm e_k\) with \(j<k\), and the four body diagonals represented by \((\pm1,\pm1,\pm1)\) up to common sign. This is the thirteen-ray configuration of Yu and Oh \cite{YuOh}. Holmsen and Lee list these rays and credit Evan DeCorte for pointing out the obstruction \cite[§1]{HL}.

Suppose there were three colours. Give each \(e_i\) colour \(i\). With \((i,j,k)\) cyclic, the pair \(e_j\pm e_k\) must split the two colours different from \(i\), since its members are perpendicular to each other and to \(e_i\). Choose one face diagonal from each pair. There are exactly two choices displaying all three colours, with colour triples \((2,3,1)\) and \((3,1,2)\). They reverse all three signs, so one choice \(e_j+\eps_i e_k\) has \(\eps_1\eps_2\eps_3=-1\). There is then a body diagonal \(h\) satisfying \(h_j=-\eps_i h_k\) for all three equations. Indeed, starting with one coordinate equal to \(1\) and following the equations around the cycle is consistent because \(\prod_i(-\eps_i)=1\). The ray \(h\) sees all three colours, a contradiction.

\paragraph{Results.}
Section~\ref{sec:six} proves \(4\le\dc(G)\le6\) by assigning colours according to the coordinates of maximal \(2\)-adic size. Section~\ref{sec:rigid} proves octahedrality for measurable four-colourings and for four-colourings with the Baire property. Section~\ref{sec:neighbourhood} proves
\[
 \min\bigl\{\chi(G[N(A)]): A\subseteq \Sph\ \text{dense and independent}\bigr\}=3 .
\]
Section~\ref{sec:seven} uses such a set to obtain the measurable seven-colouring. Throughout, measurability refers to the completion of spherical area, and a set has the \emph{Baire property} if it differs from an open set by a meagre set. Four-colour rigidity will apply to arbitrary colourings of sphere points. In the constructions we can colour rays and give antipodal points the same colour.

\section{Six dense colours}\label{sec:six}
\begin{theorem}\label{thm:six}
The sphere admits a proper colouring with six dense colour classes.
\end{theorem}

\begin{proof}
We use Baek's observation that a non-Archimedean absolute value supplies dense sets of directions with a unique largest coordinate \cite[§4.2]{HL}. Valuations appear more generally in the projective colourings of Hales and Straus \cite{HS}. A related parity construction of Godsil and Zaks colours the rational \emph{unit} sphere \cite{GZ}. Here we keep track of every tie for largest coordinate, which lets us reuse the same six colours.

Fix a non-Archimedean absolute value \(\nu\) on \(\R\) extending the \(2\)-adic absolute value on \(\Q\), with \(\nu(2)=1/2\). For existence, take a transcendence basis of \(\R/\Q\), use the Gauss absolute value on the rational function field (the maximum coefficient norm on polynomials, extended to quotients), and extend to the algebraic extension \(\R\) by the valuation extension theorem \cite[§3.1]{EP}. The algebraic extension still admits a real-valued absolute value because each value of a nonzero algebraic element has a positive power in the original value group, as follows by comparing the largest terms in a polynomial relation.

For a nonzero vector \(x=(x_1,x_2,x_3)\), put
\[
 M(x)=\{i:\nu(x_i)=\max_j\nu(x_j)\}.
\]
This depends only on the ray. If \(M(x)\cap M(y)=\{i\}\), then \(x_i y_i\) is the unique term of largest absolute value in \(x\cdot y\). The ultrametric inequality implies that a sum with a unique largest term is nonzero. Consequently,
\begin{equation}\label{eq:intersection}
 |M(x)\cap M(y)|=1\quad\Longrightarrow\quad x\cdot y\ne0 .
\end{equation}

For each \(i\), the stratum \(X_i=\{x:M(x)=\{i\}\}\) is dense in \(\Sph\). For any \(x\in\Sph\), round the coordinates of \(Tx\) to integers with coordinate \(i\) odd and the other two even. The rounding error is bounded independently of \(T\). The normalized vectors therefore tend to \(x\) as \(T\to\infty\), and each belongs to \(X_i\). Split each \(X_i\) into two dense pieces. For example, work on the projective plane, visit each member of a countable open base, and choose two fresh rays of \(X_i\), one for each piece. Put the unused rays in the first piece and lift to the sphere. Every nonempty open set contains infinitely many rays of a dense set, so the choices exist.

Give the two pieces of \(X_1\) colours \(1,2\), those of \(X_2\) colours \(3,4\), and those of \(X_3\) colours \(5,6\). For larger \(M(x)\), read the new colour from the table, using the ordinary proper colouring \(b\).
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{4}{c}{Ordinary colour \(b(x)\)}\\
\cmidrule(l){2-5}
\(M(x)\) & 1 & 2 & 3 & 4 \\ \midrule
\(\{2,3\}\)   & 5 & 6 & 3 & 4\\
\(\{1,3\}\)   & 1 & 2 & 5 & 6\\
\(\{1,2\}\)   & 1 & 2 & 3 & 4\\
\(\{1,2,3\}\) & 1 & 2 & 3 & 4\\
\bottomrule
\end{tabular}
\end{center}
To check the table, first consider a point in \(X_i\). It has no neighbours on any stratum whose index set contains \(i\), by \eqref{eq:intersection}. Every stratum whose index set omits \(i\) avoids both colours assigned to \(X_i\). Within each row the four entries are distinct, so propriety follows from that of \(b\). Two different rows indexed by pairs intersect in a single index, and \eqref{eq:intersection} applies again. Finally, each colour shared by the last row and a pair row occurs in the same column in both. Two points receiving that colour already agreed under \(b\). This checks every possible edge. Each new colour contains a dense piece of one \(X_i\).
\end{proof}

\section{Rigidity of four-colourings}\label{sec:rigid}
\begin{theorem}\label{thm:rigidity}
Let \(C_1,C_2,C_3,C_4\) give a proper colouring of \(\Sph\). If all four classes are Lebesgue measurable, the colouring is octahedral. The same conclusion holds if all four classes have the Baire property.
\end{theorem}

Holmsen and Lee call a nonempty open set \(D\) a \emph{dominating set} for \(C\) if every great circle meeting \(D\) also meets \(C\). Their Theorem~1 says that a proper four-colouring is octahedral if and only if each class has a dominating set \cite{HL}. The task here is to produce such an open set under either regularity hypothesis. An almost-everywhere statement about the great circles would be insufficient for this criterion.

\subsection{Finding three colours on one polar}
Write \(\sigma\) for normalized spherical area and \(\lambda_x\) for normalized arclength on \(E(x)\). If \(R\) is a Haar-uniform rotation, the ordered pair \((Re_1,Re_2)\) has a law symmetric in its two entries. Both entries have law \(\sigma\), and conditional on the first being \(x\), the second is uniform on \(E(x)\). These assertions follow from rotation invariance and the transitive action of the stabilizer of \(x\) on \(E(x)\). Every rotated ordered orthogonal pair has this same law.

\begin{lemma}\label{lem:essential}
Suppose the four classes are measurable, and choose Borel sets \(K_j\subset C_j\) with \(\sigma(C_j\setminus K_j)=0\). For each \(i\) there is a point \(x_0\in C_i\) such that, for each \(j\ne i\), a positive arclength subset of \(E(x_0)\cap K_j\) consists of spherical area-density points of \(K_j\).
\end{lemma}
\begin{proof}
Put \(h_j(x)=\lambda_x(E(x)\cap K_j)\). These functions are Borel. To see this, choose a continuous orthonormal frame locally in \(x^\perp\), parametrize the circle using that frame, and integrate the indicator of \(K_j\). We claim that the set of \(x\in C_i\) with all three \(h_j(x)>0\), \(j\ne i\), has positive area.

If its area were zero, recolour each vertex of \(C_i\) by the least \(j\ne i\) for which \(h_j(x)=0\), using an arbitrary one of the three colours on the exceptional null set. Keep other colours fixed. For a random ordered orthogonal pair, the probability of a monochromatic edge after this change is zero. Indeed, at most one endpoint originally belongs to \(C_i\). If it is the first endpoint and it receives \(j\), then almost surely \(h_j(x)=0\). The probability that the other endpoint lies in \(K_j\) is zero by the conditional circle law. Its probability of lying in \(C_j\setminus K_j\) is zero by its area marginal. Symmetry deals with the reverse order. Now rotate the finite four-chromatic configuration from Section~\ref{sec:intro} by one random \(R\), choosing one unit representative per ray. There are finitely many edges, so with probability one they are all proper in the resulting three colours. This is impossible.

Finally, let \(Z\) be the union of the complements \(C_j\setminus K_j\) and the points of each \(K_j\) that are not its spherical area-density points. The density theorem gives \(\sigma(Z)=0\). Enlarge \(Z\) to a Borel null set. The random-pair law shows that \(\lambda_x(E(x)\cap Z)=0\) for almost every \(x\). We may choose \(x_0\) with this property in the positive-area set just found.
\end{proof}

There is a parallel fact about open sets in the Baire case. Choose open \(U_j\) so that \(C_j\mathbin{\triangle}U_j\) is meagre. The sets \(U_j\) are pairwise disjoint because any intersection of two of them would be an open meagre subset of the sphere. In particular, \(C_j\) is comeagre relative to \(U_j\).
\begin{lemma}\label{lem:bairepoint}
For each \(i\) there is \(x_0\in C_i\) for which \(E(x_0)\) meets all three \(U_j\), \(j\ne i\).
\end{lemma}
\begin{proof}
Otherwise every \(x\in C_i\) could be given the least colour \(j\ne i\) such that \(E(x)\) misses \(U_j\). Choose a rotation that puts every vertex of the finite obstruction outside \(\bigcup_j(C_j\mathbin{\triangle} U_j)\). Such rotations are comeagre in \(\SO\). Indeed, for each fixed vertex \(v\), evaluation \(R\mapsto Rv\) is a continuous open surjection, hence the inverse image of a meagre set is meagre. Openness follows, for instance, by rotating \(Rv\) to nearby points using rotations near the identity. In the chosen copy, an unchanged vertex of colour \(j\) belongs to \(U_j\) and cannot be adjacent to a vertex recoloured \(j\). Two recoloured vertices were originally both in \(C_i\) and cannot be adjacent. This again gives a three-colouring of the obstruction.
\end{proof}

\subsection{From one polar to every nearby great circle}
Fix \(i\), take the corresponding \(x_0\) from Lemma~\ref{lem:essential} or~\ref{lem:bairepoint}, and fix an arbitrary \(p_0\in E(x_0)\). We want \(E(p)\cap C_i\ne\varnothing\) for \emph{every} \(p\) sufficiently close to \(p_0\). For each \(j\ne i\) choose \(y_j\in E(x_0)\setminus\{p_0,-p_0\}\). In the measure case choose it to be a density point in \(K_j\), and in the category case choose it in \(U_j\). The choices are possible by positive arclength and relative openness, respectively.

For a point \(p\) near \(p_0\), project \(x_0\) orthogonally onto \(p^\perp\), then normalize to obtain \(x_*(p)\). The projection is nonzero since \(p_0\perp x_0\). Parametrize nearby points of \(E(p)\) and their polars by
\begin{align}
 x_p(s)&=\cos s\,x_*(p)+\sin s\,\bigl(p\times x_*(p)\bigr),\label{eq:xp}\\
 Y_p(s,t)&=\cos t\,p+\sin t\,\bigl(p\times x_p(s)\bigr).\label{eq:pencil}
\end{align}
Here \(Y_p(s,t)\perp x_p(s)\). For a fixed \(s\), \(t\) runs around the meridian with poles \(p,-p\) in the family depicted in Figure~\ref{fig:pencil}. We need one value of \(s\) for which this meridian contains a point of each of the three other colours.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  declare function={hp(\s,\t)=cos(40-\s)*sin(\t);
                    vp(\s,\t)=-sin(16)*sin(40-\s)*sin(\t)+cos(16)*cos(\t);},
  every node/.style={font=\small},line cap=round,line join=round]
\begin{scope}[x=1.57cm,y=1.57cm]
 \draw[linegray!75] (0,0) circle(1);
 \draw[densely dashed,linegray!70] (0,0) ellipse (1 and .276);
 \foreach \s in {-13,13}
    \draw[linegray!75,samples=70,smooth,domain=0:180,variable=\t]
      plot ({hp(\s,\t)},{vp(\s,\t)});
 \draw[inkblue,thick,samples=70,smooth,domain=0:180,variable=\t]
      plot ({hp(0,\t)},{vp(0,\t)});
 \foreach \t/\col/\name in {44/sea/y_1,83/ochre/y_2,120/plum/y_3}
   {\fill[\col] ({hp(0,\t)},{vp(0,\t)}) circle(1.55pt);
    \node[anchor=west,inner sep=2pt,fill=white,fill opacity=.8,text opacity=1]
          at ({hp(0,\t)+.025},{vp(0,\t)}) {\(\name\)};}
 \fill (0,{cos(16)}) circle(1.1pt) node[above=3pt] {\(p_0\)};
 \fill (0,{-cos(16)}) circle(1.1pt) node[below=3pt] {\(-p_0\)};
 \fill[inkblue] ({-sin(40)},{-sin(16)*cos(40)}) circle(1.3pt)
       node[above=3pt,fill=white,inner sep=1pt] {\(x_0\)};
\end{scope}
\begin{scope}[shift={(5.1cm,-1.55cm)},x=1cm,y=1cm]
 \draw[-{Stealth[length=4pt]},linegray] (-1.42,0) -- (1.52,0) node[right] {\(s\)};
 \draw[-{Stealth[length=4pt]},linegray] (-1.24,-.09) -- (-1.24,3.28) node[above] {\(t\)};
 \foreach \yy/\col/\jj in {.65/sea/1,1.57/ochre/2,2.52/plum/3}{
   \filldraw[fill=\col!13,draw=\col] (-.88,\yy-.23) rectangle (.88,\yy+.23);
   \node[anchor=east,inner sep=2pt] at (-1.31,\yy) {\(t_{\jj}\)};}
 \draw[inkblue,semithick,dashed] (.29,0) -- (.29,3);
 \node[anchor=north,align=center,inner sep=3pt] at (.29,0) {common \(s\)};
\end{scope}
\end{tikzpicture}
\caption{At \(p=p_0\) the central meridian is \(E(x_0)\). In the parameter rectangles, one shared \(s\) selects a meridian and three independent choices of \(t\) select points on it. Each rectangle marks a neighbourhood of a chosen point \(y_j\) in which we seek colour \(j\). The three colours are relabelled for the figure.}
\label{fig:pencil}
\end{figure}

Choose \(t_j\) so that \(Y_{p_0}(0,t_j)=y_j\). We have \(\sin t_j\ne0\) since \(y_j\ne\pm p_0\). The area Jacobian of \((s,t)\mapsto Y_p(s,t)\) is \(|\sin t|\) because the two partial derivatives are perpendicular and have lengths \(|\sin t|\) and \(1\). Thus, near each \((0,t_j)\) the map is a local diffeomorphism. For every nearby \(p\), it is injective on a common small rectangle about \((0,t_j)\). Indeed, on an interval of \(t\)'s avoiding multiples of \(\pi\), the coordinate \(Y_p(s,t)\cdot p=\cos t\) determines \(t\), and then \(p\times x_p(s)\) determines \(s\) on an interval of length less than \(2\pi\).

In the measure case, take \(\delta>0\), allow \(d(p,p_0)<\delta\), and let \(s\) be uniform in \((-\delta,\delta)\). Independently choose \(t'_j\) uniformly in \((t_j-\delta,t_j+\delta)\) for \(j\ne i\). By smoothness in \(p,s,t\), each point \(Y_p(s,t'_j)\) lies in a spherical ball \(B(y_j,c\delta)\) for a fixed \(c\). By the Jacobian bound and injectivity its distribution has density at most \(c'\delta^{-2}\) with respect to \(\sigma\), uniformly in \(p\). Hence
\[
 \Pr\bigl(Y_p(s,t'_j)\notin K_j\bigr)
 \le c'\delta^{-2}\,\sigma\bigl(B(y_j,c\delta)\setminus K_j\bigr)=o(1)
 \qquad(\delta\downarrow0).
\]
The last equality uses spherical area density at \(y_j\) and the \(O(\delta^2)\) area of the ball. For small enough \(\delta\), summing the three bounds gives a number less than one. For each allowed \(p\) there is therefore a choice with all three desired colours on \(E(x_p(s))\). The shared \(s\) is essential here.

In the category case, shrink the same intervals and the neighbourhood of \(p_0\) so that \(Y_p(s,t'_j)\in U_j\) throughout. For fixed \(p\), the map from the open product of the four parameter intervals, with coordinates \((s,(t'_j)_{j\ne i})\), to \(U_j\) given by \(Y_p(s,t'_j)\) is continuous and open. It is a coordinate projection followed by a local diffeomorphism. The inverse image of \(C_j\cap U_j\) is comeagre. The intersection of the three inverse images is nonempty by the Baire category theorem. Again a single \(E(x_p(s))\) meets all three other colours.

\begin{proof}[Conclusion of Theorem~\ref{thm:rigidity}]
In both cases \(x_p(s)\) must have colour \(i\), since it is perpendicular to a point of each other colour. It also belongs to \(E(p)\), so every \(p\) in a neighbourhood of \(p_0\) has \(E(p)\cap C_i\ne\varnothing\). This holds for each \(p_0\in E(x_0)\). By compactness a full open \(\eta\)-neighbourhood of \(E(x_0)\) is covered by these neighbourhoods for some \(\eta>0\). For every \(p\),
\[
 d\bigl(p,E(x_0)\bigr)=\arcsin |p\cdot x_0|=d\bigl(x_0,E(p)\bigr).
\]
Thus any great circle meeting the open cap \(B(x_0,\eta)\) meets \(C_i\). This cap dominates \(C_i\). Apply the Holmsen--Lee characterization to the four resulting caps.
\end{proof}

Conversely, any octahedral colouring agrees off three great circles with a Borel octant colouring, so its classes have both regularity properties. In particular, a dense proper four-colouring would have at least two nonmeasurable classes, since the complement of a union of three measurable classes is measurable. The same statement holds for failure of the Baire property. For related uses of measure in geometric colouring, Falconer \cite{Falconer} studies distances in measurable covers, and DeCorte and Pikhurko \cite[Lemma~8.5]{DP} use density points and spherical incidence averaging to realize a prescribed angle. Here the joint choice of a meridian yields pointwise domination for the Holmsen--Lee theorem.

\section{A dense set with a three-colourable neighbourhood}\label{sec:neighbourhood}
\begin{theorem}\label{thm:neighbourhood}
There exists a countable dense independent set \(A\subset\Sph\) with \(\chi(G[N(A)])=3\). For every dense \(D\subset\Sph\), the graph \(G[N(D)]\) contains a triangle.
\end{theorem}

Noel proved that the neighbourhood of every \emph{somewhere} dense subset contains an odd cycle \cite[Theorem~2.3]{Noel}. Thus the lower bound of three already holds under a weaker density assumption. For everywhere dense sets there is a short direct argument giving the stronger conclusion of a triangle.

\begin{proof}[The triangle]
We seek \(a_1,a_2,a_3\in D\) and an orthonormal basis \(Re_1,Re_2,Re_3\) with \(a_i\cdot Re_i=0\). Start with \(a^0=(e_2,e_3,e_1)\) and \(R=\id\). Let \(F(a,R)=(a_i\cdot Re_i)_{i=1}^3\). The derivative in an infinitesimal rotation of axial vector \(w\) has \(i\)-th entry
\[
 a_i^0\cdot(w\times e_i)=(e_i\times a_i^0)\cdot w .
\]
The three row vectors are \(e_3,e_1,e_2\). The derivative in \(R\) is invertible. In local coordinates the implicit function theorem therefore gives a solution \(R\) for every triple \(a\) near \(a^0\). Choose each \(a_i\in D\) in its prescribed neighbourhood. The three \(Re_i\) give the triangle. This perturbation follows the method of Noel \cite[§3]{Noel}, who in turn credits Cherkashin and Voronov \cite{CV} for the use of the implicit function theorem in this setting.
\end{proof}

\subsection{Projective lines and transitions}
For the upper bound work in the real projective plane \(\RP^2\). A point \([z]\) is the line spanned by \(z\ne0\). Two projective points are adjacent when their representatives are perpendicular. A projective colouring lifts to the sphere. Conversely, choosing one sphere representative per ray gives a copy of the projective graph, so the chromatic numbers agree on any antipodally symmetric set and its projective image.

Choose a countable dense set of poles
\[
 A=\{a_i=[1:u_i:v_i]:i\ge1\}
\]
such that the entire family \(u_1,v_1,u_2,v_2,\ldots\) is algebraically independent over \(\Q\). To construct one, enumerate a countable rectangle base of the affine chart \([1:u:v]\). In each rectangle choose \(u_i\), and then \(v_i\), transcendental over the field generated over \(\Q\) by all previous choices. The algebraic closure of each such countable field in \(\R\) is countable. The chart is dense in \(\RP^2\), so this suffices. The use of algebraically independent coordinates for dense sets has a close precedent in Didin and Voronov \cite[Theorem~1]{DV}. Their Question~2 concerns the related unit-distance graph on a union of Euclidean circles.

Write \(L_i=a_i^\perp\) for the projective polar line. For \(i\ne j\),
\(1+u_i u_j+v_i v_j\ne0\) by algebraic independence, and the same expression is positive for \(i=j\). Thus \(A\) is independent and none of its points lies on any \(L_i\). Assign each vertex \(z\) of \(N(A)=\bigcup_i L_i\) the least label \(i\) with \(z\in L_i\). This makes the label unambiguous at line intersections.

Starting from \(z\in L_i\), there is exactly one neighbour of \(z\) on \(L_j\). It is the projective point represented by \(a_j\times z\), where the same symbols denote vector representatives. The vector is nonzero since \(a_j\notin L_i\), and spans \(a_j^\perp\cap z^\perp\). The resulting map \(L_i\to L_j\) is a projective isomorphism because the linear cross-product map is injective on the underlying two-dimensional plane. A walk with successive labels \(i_0,i_1,\ldots,i_m\) is therefore determined by its starting vertex whenever it exists.

Write the point of \(L_i\) with homogeneous coordinates \([s:t]\) as
\[
 [\, -v_i s-u_i t:t:s\,].
\]
Taking the cross product with \((1,u_j,v_j)\) gives the transition matrix in the source and target coordinates,
\begin{equation}\label{eq:M}
 M_{ij}=
 \begin{pmatrix}
 u_jv_i & 1+u_i u_j\\
 -(1+v_i v_j) & -u_i v_j
 \end{pmatrix},
 \qquad
 \det M_{ij}=1+u_i u_j+v_i v_j .
\end{equation}
For a walk \(W\) let \(P_W=M_{i_{m-1}i_m}\cdots M_{i_0i_1}\). For a closed walk its initial projective coordinate is an eigenline of \(P_W\). We use this fixed line to extract a parity constraint. Encoding walks by products of edge labels is familiar from gain graphs \cite{Zaslavsky}; the constraint below uses the specific matrices in \eqref{eq:M}.

\subsection{A common edge type in every odd cycle}
The \emph{type} of an edge whose endpoint labels are \(i,j\) is the unordered pair \(\{i,j\}\), allowing \(i=j\). For a walk \(W\), let \(n_{ij}(W)\) count its steps of this type, in either direction.
\begin{lemma}\label{lem:parity}
If \(W,W'\) are odd closed walks based at the same vertex of \(N(A)\), then
\[
 n_{ij}(W)\equiv n_{ij}(W')\pmod 2
 \qquad\text{for every edge type }\{i,j\}.
\]
\end{lemma}
\begin{proof}
Put \(P=P_W\) and \(Q=P_{W'}\). At the chosen coordinates of the poles, the common base vertex gives a common eigenline. On that line \(PQ-QP\) vanishes, so \(\det(PQ-QP)=0\). This determinant is a polynomial with integer coefficients in the finitely many \(u_i,v_i\) used by the walks. Since those numbers are algebraically independent, the determinant vanishes identically.

Set all these \(v_i\) equal to zero, retaining the \(u_i\) as indeterminates. The specialized determinant still vanishes. Each transition now has the following action on \(w=s/t\),
\begin{equation}\label{eq:inversion}
 w\longmapsto \frac{c_{ij}}{w},\qquad c_{ij}=-(1+u_i u_j)=c_{ji}.
\end{equation}
The geometric reason for this formula can also be seen in Figure~\ref{fig:lines}. Work in the field of rational functions in the remaining \(u_i\)'s, where every \(c_{ij}\) is nonzero. Write \(c_1,\ldots,c_m\) for the edge factors along \(W\). Since \(m\) is odd, composing the inversions gives \(w\mapsto C_W/w\), with
\[
 C_W=\frac{c_1c_3\cdots c_m}{c_2c_4\cdots c_{m-1}}.
\]
Hence the specialized \(P,Q\) are nonzero scalar multiples of
\(\left(\begin{smallmatrix}0&C_W\\1&0\end{smallmatrix}\right)\)
and
\(\left(\begin{smallmatrix}0&C_{W'}\\1&0\end{smallmatrix}\right)\).
For these two representatives the determinant of their additive commutator is
\(-\bigl(C_W-C_{W'}\bigr)^2\). We conclude that \(C_W=C_{W'}\).

For distinct unordered pairs the polynomials \(1+u_i u_j\) are nonassociated irreducibles over \(\Q\). For \(i\ne j\) the polynomial is primitive and linear in \(u_i\) over the rational function field in the other variables, so Gauss's lemma applies. For \(i=j\), \(1+u_i^2\) is irreducible over \(\Q\) and stays prime on adjoining the other indeterminates. By unique factorization, the exponent of each \(1+u_i u_j\) is the same in \(C_W\) and \(C_{W'}\). Each traversal contributes \(1\) or \(-1\) to that exponent according to its position in the walk. Modulo two the exponent is exactly \(n_{ij}\). This proves the lemma.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.65cm,y=.83cm,line cap=round,every node/.style={font=\small}]
 \draw[linegray!65,-{Stealth[length=4pt]}] (-1.65,0)--(1.05,0) node[right]{\(X\)};
 \draw[linegray!65,-{Stealth[length=4pt]}] (0,-1.04)--(0,1.74) node[above]{\(Z\)};
 \draw[sea,thick] (.5,-.96)--(.5,1.7) node[above]{\(L_i\)};
 \draw[plum,thick] (-1,-.96)--(-1,1.7) node[above]{\(L_j\)};
 \draw[inkblue,densely dashed] (.5,1)--(-1,-.5);
 \fill[sea] (.5,1) circle(1.7pt) node[anchor=west,inner sep=3pt] {\((\tfrac12,1)\)};
 \fill[plum] (-1,-.5) circle(1.7pt) node[anchor=east,inner sep=3pt] {\((-1,-\tfrac12)\)};
\end{tikzpicture}
\caption{The specialization \(v_i=v_j=0\) in the affine chart \([X:1:Z]\). On \(L_i\) a point is \([-u_i:1:w]\), and on \(L_j\) it is \([-u_j:1:w']\). Orthogonality means \(ww'=-(1+u_i u_j)\). The dashed segment joins a pair of orthogonal rays for \(u_i=-1/2\) and \(u_j=1\). It represents an edge of the graph.}
\label{fig:lines}
\end{figure}

\begin{proof}[Completion of the three-colouring]
Consider a connected component \(H\) that contains an odd cycle. Fix a base vertex on such a cycle and let \(W\) traverse it. At least one edge type \(\{i,j\}\) occurs an odd number of times, since \(W\) has odd length. For any other odd cycle in \(H\), take a path from the base vertex to it, traverse the cycle, and retrace the path. The two copies of the path contribute an even number to every type count. Lemma~\ref{lem:parity} now implies that the chosen type occurs oddly on every odd cycle of \(H\).

The subgraph of \(H\) induced by the vertices with labels in \(\{i,j\}\) is bipartite. If \(i=j\) it is a matching together with isolated vertices. If \(i\ne j\), its same-label edges form one matching and its different-label edges form a second matching. Indeed, a point has at most one neighbour on either specified projective line. In a union of two matchings every cycle alternates between them and has even length.

Take one side \(S\) of a bipartition of this induced subgraph. It is independent in \(H\), and every edge of the chosen type has an endpoint in \(S\). Hence \(H-S\) has no odd cycle and is bipartite. Giving \(S\) a third colour finishes \(H\). Components without odd cycles can be coloured with two colours from the same palette. This colours \(N(A)\) in three colours. The antipodal lift of \(A\) gives a countable dense independent set in \(\Sph\), and the triangle argument proves equality.
\end{proof}

\section{Seven dense colours with regularity}\label{sec:seven}
\begin{corollary}\label{cor:seven}
There is a proper seven-colouring of \(\Sph\) in which every class is dense, Lebesgue measurable and has the Baire property. If \(\dc^{\mathrm{Leb}}\) and \(\dc^{\mathrm{BP}}\) are the respective minima when each class is required to satisfy the indicated regularity condition, then
\[
 5\le\dc^{\mathrm{Leb}}(G)\le7,\qquad 5\le\dc^{\mathrm{BP}}(G)\le7 .
\]
\end{corollary}
\begin{proof}
Work on \(\RP^2\) with the countable set \(A\) of Section~\ref{sec:neighbourhood}. Partition it into four dense subsets \(A_1,\ldots,A_4\), by taking four fresh points in each basic open set and distributing the rest. Keep the octahedral colouring \(b\) off \(A\) and give every \(a\in A_i\) colour \(i\). Since \(A\) is independent, the only possible conflicts have an endpoint in
\[
 B=\{x\notin A:x\perp a\text{ for some }a\in A_{b(x)}\}.
\]
As \(B\subset N(A)\), it admits a proper colouring with the three fresh colours \(5,6,7\). Recolouring \(B\) this way gives a proper colouring, and the four original colours are already dense. This use of a countable dense set and the removal of its conflicting neighbours is related to the construction in \cite[Theorem~1]{DV}.

It remains to make colours \(5,6,7\) dense as well. Fix a three-colouring of the whole projective graph induced by \(N(A)\). Every component of this graph is countable. Indeed, each vertex of \(N(A)\) is distinct from every pole \(a_i\), so it has at most one neighbour on each of the countably many lines \(L_i\). Thus the vertices at each finite graph distance form a countable set. On the other hand, any nonempty open set \(O\) contains uncountably many points of \(B\). Take a smaller open set \(V\subset O\) inside an open octant of colour \(i\). The poles whose polar meets \(V\) form a nonempty open set. For nonemptiness take any pole perpendicular to some \(z\in V\). For openness, project \(z\) onto the polar of a nearby pole and normalize. The result is still in \(V\). Choose such a pole \(a\in A_i\). An open arc of \(a^\perp\) lies in \(V\), and all of it lies in \(B\) since \(a^\perp\) misses \(A\).

Enumerate the pairs \((O,k)\) of a basic open set and \(k\in\{5,6,7\}\). For each pair choose a point of \(B\cap O\) in a previously unused component and permute the three colours in that component so the point receives \(k\). Countability of components and the open-arc observation guarantee the choice at each stage. This gives each of the three classes on \(N(A)\) a dense subset in \(B\). Restrict the resulting three-colouring to \(B\) in our seven-colouring. All seven classes are now dense and propriety is preserved.

On the sphere the resulting colouring differs from \(b\) only on the countable antipodal lift of \(A\) and a countable union of great circles. This exceptional set is both null and meagre. Every subset of it is measurable for completed spherical area and has the Baire property. The original classes of \(b\) are Borel, giving both regularity assertions. The lower bounds follow from Theorem~\ref{thm:rigidity}, since no octahedral four-colouring has dense classes.
\end{proof}

\paragraph{The remaining question.}
The unrestricted possibilities for the Holmsen--Lee minimum are \(4,5,6\). A dense four-colouring would in particular be non-octahedral and would evade both regularity conclusions of Theorem~\ref{thm:rigidity}. The exact value three in Theorem~\ref{thm:neighbourhood} concerns the neighbourhood of a dense independent set. Extending a colouring of that neighbourhood to a dense colouring of the whole sphere is the additional difficulty in the original problem.

\paragraph{Preparation of this draft.}
At the submitter's request, OpenAI's ChatGPT proposed the arguments, prepared the manuscript and drew the figures. The project is offered for independent verification and further development. All mathematical deductions are given in the text. The diagrams are generated by the \LaTeX{} source from the parametrizations and coordinates in the proofs.

\end{document}